\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,booktabs,array,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype,xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref,balance}
\hypersetup{pdftitle={Exact fermion nodal classification and explicit weak-coupling intervals in a harmonic trap},pdfauthor={Mark Gladden},pdfsubject={CXS61-09a harmonic global Kato classification}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}

\newcommand{\HH}{\mathcal H}
\newcommand{\F}{\mathcal F}
\newcommand{\K}{\mathcal K}
\newcommand{\cR}{\mathcal R}
\newcommand{\cL}{\mathcal L}
\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\norm}[1]{\lVert#1\rVert}

\DeclareMathOperator{\Dom}{D}
\title{Exact fermion nodal classification and explicit\\weak-coupling intervals in a harmonic trap}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{9 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
An anisotropic harmonic trap can place both populations of a two-component fermion system in the transverse ground band. Its noninteracting ground state then has $N!M!$ labeled nodal domains. We prove an exact classification of the weakly interacting sector ground state for every fixed $N,M\ge2$ and every real inversion-even pair potential in the global absolute two-dimensional Kato class. If the interaction is additive in the fixed trap axes, the factorial count persists. Otherwise, every sufficiently small nonzero coupling of either sign gives exactly two domains. We express the full translated double-seam response as an Ornstein--Uhlenbeck resolvent product applied to a mixed derivative, and prove that its nullspace consists exactly of additive interactions. A continuous heat representation of the dual-form reduced inverse makes this identity valid for discontinuous and singular potentials without requiring the potential insertion $V\Psi_0$ to lie in $L^2$. Fixed finite exchange witnesses, compact path protection and ground-state tiling complete the topological argument. The general Kato threshold remains qualitative. For bounded interactions we also derive an explicit global eigenvector remainder and combine it with finite seam margins and complete connector bounds. This yields analytic nonzero coupling intervals for four-particle cosine and Gaussian interactions and an unequal-population five-particle Gaussian example. In the latter, a finite spectator term opens seams whose centered confluent response vanishes. Scoped Lean proofs verify the five-particle geometry, complete exchange paths and a conditional connected-component theorem; the spectral and Kato analysis remains analytic. Nodal connectivity alone supplies no transport or sampling-rate conclusion.
\end{abstract}\vspace{0.8em}]

\section{Introduction}\label{sec:intro}
Weak correlations can join fermionic nodal domains that are disconnected in a product state. The existence of this mechanism does not answer a sharper question: which physical pair interactions must produce such a reconnection in the exact ground state? An additive interaction can preserve longitudinal ordering barriers even when it is nonzero. Signed interactions can cancel a response at a chosen configuration. A complete result must distinguish a genuine obstruction from a poorly chosen witness.

We address this question in a common anisotropic harmonic trap whose two populations occupy only the transverse ground band at zero coupling. The interaction is the same for all unordered pairs, including pairs within either population. The classification is by additivity in the trap axes, not by positivity, smoothness or a positive Fourier transform. Its analytic class contains every bounded measurable interaction and also singular functions outside every local $L^p$ class with $p>1$.

The underlying reconnection and tiling ideas have substantial precedents. Ceperley established the fermion tiling principle~\cite{ceperley}. Shumway and Ceperley described the local crossing $xy$ and its opening $xy+\sigma$, together with joint exchanges~\cite{shumway}. Bressanini, Ceperley and Reynolds used nonvanishing reference configurations and rotations~\cite{bcr}; Bressanini later discussed the same strategy for exact-state two-domain arguments~\cite{bressanini}. Mitas gave arbitrary-size weak-correlation BCS two-cell constructions under nonzero-correlation and rotational-invariance assumptions~\cite{mitaslong,mitasshort}. Pfaffian, partially polarized and effectively one-dimensional examples further delimit what is already known~\cite{bajdich,bajdichreview}.

Our contribution is the interaction-wide classification in the specific exact Hamiltonian below. The key is the complete nullspace of its translated physical response, followed by finite rather than merely confluent exchange geometry. In particular, we derive nonvanishing reference configurations from the physical pair potential and protect complete exchange paths without rotational symmetry. Standard Kato semigroup theory and Ornstein--Uhlenbeck (OU) calculus are tools, not new results here~\cite{bhl,mpp,kato}. Caffarel, Krokidis and Mijoule studied nonconservation of nodal-cell number in varying Hamiltonians~\cite{ckm}. Their full text has not been obtained for this comparison, so overlap with their exact hypotheses remains unresolved. We make no exhaustive priority claim.

The constructive part addresses a different question: can one close an actual nonzero interval without replacing complete paths by pictures or replacing a finite spectator by a limiting configuration? For bounded interactions, a sector spectral projection and harmonic heat bound provide a global Taylor remainder. We join that bound to physical seam margins, neighborhood curvature bounds and every connector minimum. Two four-particle examples and a five-particle unequal-population example then have explicit, albeit very small, sufficient intervals. The unequal case exposes a lower-degree finite-cofactor contribution that survives when the centered confluent response vanishes. Table~\ref{tab:certificates} summarizes the closed instances. These quantitative examples supplement the classification; they do not make its singular-Kato threshold effective.

\section{Model and exact classification}\label{sec:model}
Write $L=N+M$ and $R=(r_1,\ldots,r_L)$, with $r_a=(x_a,y_a)\in\R^2$. Let $\HH\subset L^2(\R^{2L})$ be the subspace antisymmetric separately under $S_N$ and $S_M$. In units $\hbar=m=1$, define the form sum
\begin{equation}\label{eq:H}
\begin{split}
H_g&=H_0+gV,\qquad V(R)=\sum_{a<b}w(r_a-r_b),\\
H_0&=\sum_{a=1}^L\left[-\frac12\Delta_a+
\frac{\omega_x^2x_a^2+\omega_y^2y_a^2}{2}\right].
\end{split}
\end{equation}
The hypotheses throughout are
\begin{equation}\label{eq:band}
N,M\ge2,\qquad \omega_x>0,\qquad
\omega_y>(\max\{N,M\}-1)\omega_x.
\end{equation}
The pair function $w$ is measurable, real, finite almost everywhere and inversion even: $w(-r)=w(r)$ almost everywhere. Separate $x$ and $y$ reflection symmetry is unnecessary. Let
\begin{equation}\label{eq:kato}
\begin{split}
G_t(r)&=(4\pi t)^{-1}e^{-|r|^2/(4t)},\\
\kappa_w(T)&=\sup_{a\in\R^2}\int_0^T(G_t*|w|)(a)\,dt.
\end{split}
\end{equation}
The global absolute Kato condition $w\in\K_2$ means $\kappa_w(T)\to0$ as $T\downarrow0$. It controls both signs and uniform behavior at spatial infinity. The supremum is outside the time integral.

A nodal domain is a connected component of the open nonzero set of a continuous real eigenfunction on the full labeled space $\R^{2L}$. This is neither an unlabeled quotient nor a count for a trial wavefunction.

\begin{theorem}[Additive or two domains]\label{thm:main}
For each fixed set of data satisfying \eqref{eq:band} and $w\in\K_2$ as above, there is $g_*>0$ such that the ground state of $H_g$ in $\HH$ is simple, real, continuous and gapped for $|g|<g_*$. For every real $0<|g|<g_*$ its number of nodal domains is
\begin{equation}\label{eq:count}
\begin{cases}
N!M!,&w(x,y)=f(x)+h(y)\quad\text{a.e.},\\
2,&\text{otherwise}.
\end{cases}
\end{equation}
At $g=0$ the number is $N!M!$. Additivity is in the fixed trap axes.
\end{theorem}

The threshold depends on the complete fixed data and the finite paths used in the proof. It is not uniform in populations, frequencies, range or singularity, and is not computed in this generality. Sections~\ref{sec:quantitative}--\ref{sec:five} give separate effective bounded-interaction instances. The qualitative theorem includes both signs of coupling; the protected exchange geometry may depend on that sign.

The proof is organized by the response classification: the full translated double-seam response vanishes exactly for additive interactions. A nonzero response supplies fixed finite witnesses, which protect joint-exchange paths in the exact state; permutation connectivity and ground-state tiling then give two domains. Additivity instead yields an exactly separated ground branch. For fixed data we choose a displacement, positive transverse widths and one nonzero spectator spacing for the finite witness list, then boxes and compact connectors for both coupling signs, and only afterward shrink the coupling interval.

Let $\phi_j$ and $\chi_q$ denote normalized one-dimensional oscillator eigenfunctions of frequencies $\omega_x$ and $\omega_y$. Their energies are $\epsilon_j=(j+\tfrac12)\omega_x$ and $\nu_q=(q+\tfrac12)\omega_y$. Condition \eqref{eq:band} gives
\begin{equation}\label{eq:psi0}
\begin{split}
\Psi_0&=D_ND_M,\\
D_n&=C_ne^{-\omega_x\sum_{a=1}^n x_a^2/2}
\prod_{a<b}(x_b-x_a)\prod_{a=1}^n\chi_0(y_a),\\
C_n^2&=\frac{(\omega_x/\pi)^{n/2}(2\omega_x)^{n(n-1)/2}}
{n!\prod_{j=0}^{n-1}j!}.
\end{split}
\end{equation}
The zero-coupling chambers are the $N!M!$ products of longitudinal ordering wedges. The sector ground energy and gap are
\begin{equation}\label{eq:gap}
\begin{split}
E_0&=\frac{\omega_x}{2}(N^2+M^2)+\frac{L\omega_y}{2},\\
\Delta_0&=\min\{\omega_x,\omega_y-(\max\{N,M\}-1)\omega_x\}.
\end{split}
\end{equation}
Replacing a top occupied orbital by the next longitudinal orbital or the first transverse orbital realizes these costs. Other allowed replacements cost at least their minimum.

\begin{corollary}\label{cor:Lp}
Every nonzero real inversion-even $w\in\K_2\cap L^p(\R^2)$, $1\le p<\infty$, belongs to the two-domain branch. In particular, this holds for every nonzero bounded compactly supported interaction.
\end{corollary}
The hypotheses do not include contact distributions, infinite hard cores, arbitrary merely local-Kato potentials, population-one or fully polarized systems, multiple occupied transverse bands, species-dependent traps or general nonharmonic confinement.

\section{Kato perturbation and continuous eigenvectors}\label{sec:regularity}
For free configuration Brownian motion with generator $\Delta_R/2$, each difference $r_a-r_b$ has generator $\Delta$ in two dimensions. Hence, with $P=\binom L2$,
\begin{equation}\label{eq:lift}
\sup_R\mathbb E_R\int_0^T|V(B_s)|\,ds\le P\kappa_w(T).
\end{equation}
Thus $V$ is globally Kato in configuration space and infinitesimally form bounded relative to the kinetic energy. The harmonic potential $U\ge0$ is locally Kato, not globally Kato. This is sufficient: $(U+gV)_-$ is bounded by $|g||V|$, so $U+gV$ is Kato decomposable. This is the Kato-decomposable convention of Ref.~\cite[Definition 2.1 and Remarks 2.2]{bhl}; it is necessary when applying its continuity results.

The forms of $H_g$ have a common domain, are analytic in $g$, and retain compact resolvent by the infinitesimal form bound and harmonic confinement. Analytic perturbation of the isolated simple eigenvalue~\cite{kato} gives a sector eigenbranch near zero in $L^2$. A smaller neighborhood preserves its ground-state ordering and positive gap. Give it unit $L^2$ norm, real values for real $g$, and positive overlap with $\Psi_0$.

\begin{lemma}[Compact uniform Taylor expansion]\label{lem:CK}
On every compact $K\subset\R^{2L}$, this branch has continuous representatives and
\begin{equation}\label{eq:Taylor}
\Psi_g=\Psi_0+g\Psi_1+O_K(g^2)\qquad\text{in }C(K).
\end{equation}
No spatial differentiability of $w$ or $\Psi_g$ is assumed.
\end{lemma}
\begin{proof}
For fixed $t>0$, the Feynman--Kac formula is
\begin{equation}\label{eq:FK}
\begin{gathered}
S_g(t)F(R)=\mathbb E_R\left[e^{-\int_0^t U(B_s)ds}
 e^{-gA_t}F(B_t)\right],\\
A_t=\int_0^t V(B_s)ds.
\end{gathered}
\end{equation}
Given $c>0$, \eqref{eq:lift} makes $cP\kappa_w(\tau)<1$ for sufficiently small $\tau$. Expanding ordered occupation moments gives the Khasminskii geometric bound for $\mathbb E e^{c\int_0^\tau|V|}$. The Markov property iterates it to any fixed $t$. Since $U\ge0$, Cauchy--Schwarz in \eqref{eq:FK} and the free heat bound give, uniformly for $|g|\le b$,
\begin{equation}\label{eq:ultra}
\norm{S_g(t)}_{L^2\to L^\infty}\le C(t,b,V)t^{-L/2}.
\end{equation}
The exponent is $2L/4$, not a one-particle exponent.

Use a larger disk $b+\eta$ and $|A|^n/n!\le\eta^{-n}e^{\eta|A|}$ to control the Taylor coefficients. This proves holomorphy of $S_g(t)$ as an $L^2\to L^\infty$ map. For real $g$, Kato semigroup continuity gives continuous image functions~\cite[Theorem 4.1]{bhl}. Uniform limits of real-parameter difference quotients show that each Taylor coefficient has a continuous representative. On $K$, the same series therefore converges in $C(K)$. The identity $\Psi_g=e^{tE_g}S_g(t)\Psi_g$ transfers this expansion to the analytic $L^2$ eigenvector. Real normalization yields \eqref{eq:Taylor} and $\langle\Psi_0,\Psi_1\rangle=0$.
\end{proof}
The complex-parameter operator argument above is separate from the real-parameter continuity theorem in Ref.~\cite{bhl}. In particular, mere local $L^1$ convergence cannot be substituted into that reference's Kato approximation theorem.

\section{The reduced inverse as a continuous function}\label{sec:inverse}
This step connects the form derivative to a pointwise value on a double seam. It avoids the unjustified assumption $V\Psi_0\in L^2$.

\begin{lemma}[Continuous reduced form inverse]\label{lem:inverse}
All operators in this lemma act in $\HH$. Put $A=H_0-E_0$, $Q=I-|\Psi_0\rangle\langle\Psi_0|$, and $\F=\Dom((A+1)^{1/2})$, with anti-dual $\F^*$. Set $f=V\Psi_0\in\F^*$ and $c=\langle\Psi_0,f\rangle$. The locally uniform improper integral
\begin{equation}\label{eq:U}
U_f(R)=\int_0^\infty
\left[e^{tE_0}e^{-tH_0}f(R)-c\Psi_0(R)\right]dt
\end{equation}
is the unique continuous representative of $A_Q^{-1}Qf\in\F$, and $\Psi_1=-U_f$. Here $Q$ extends to $\F^*$ by $Qf=f-c\Psi_0$.
\end{lemma}
\begin{proof}
\emph{Form membership.} The Kato form bound and weighted Cauchy--Schwarz give
\begin{equation}\label{eq:formpair}
|\langle u,f\rangle|
\le\left(\int |V||\Psi_0|^2\right)^{1/2}
\left(\int |V||u|^2\right)^{1/2}\le C\norm{u}_{\F}.
\end{equation}
Thus $f\in\F^*$ and $c$ is finite. Also $f$ is represented by a locally integrable function, since $\Psi_0$ is smooth and bounded. Inversion evenness makes the all-pair potential permutation invariant, so $f$ lies in the dual of the same sector. The positive gap is $A\ge\Delta_0$ on $Q\HH$; this statement would be false on the full unsymmetrized space.

\emph{Positive time.} Spectral calculus gives
\begin{equation}\label{eq:dualsmooth}
\norm{e^{-aA}}_{\F^*\to\HH}
\le\sup_{\lambda\ge0}(1+\lambda)^{1/2}e^{-a\lambda}<\infty
\end{equation}
for $a>0$. A second positive-time harmonic semigroup factor maps $\HH$ to bounded continuous functions. To identify the kernel and dual-form actions, take
\[
V_m=\mathbf1_{\{|R|\le m\}}\max\{-m,\min\{V,m\}\},
\]
which is permutation invariant, bounded and compactly supported. Put $f_m=V_m\Psi_0$. Since $|V-V_m|\le|V|$, the same weighted Cauchy--Schwarz bound gives
\begin{equation}\label{eq:truncation}
\norm{f-f_m}_{\F^*}
\le C\left(\int|V-V_m||\Psi_0|^2\right)^{1/2}\longrightarrow0.
\end{equation}
The integral tends to zero by dominated convergence. Two positive-time smoothing factors therefore give convergence of $e^{-tA}f_m$ in $C(K)$. For each $R$, Gaussian kernel domination and the uniform local mass implied by \eqref{eq:lift} also give convergence of the kernel integrals by dominated convergence. Kernel and form actions agree for $f_m\in L^2$, hence in the limit. Every positive-time integrand in \eqref{eq:U} is consequently continuous.

\emph{Short time.} Harmonic heat domination by the free kernel and the boundedness of $\Psi_0$ imply, for $0<\varepsilon\le1$,
\begin{equation}\label{eq:shortU}
\begin{split}
\sup_R\int_0^\varepsilon|e^{-tA}Qf(R)|dt
&\le e^{\varepsilon E_0}\norm{\Psi_0}_\infty P\kappa_w(\varepsilon)\\
&\quad+\varepsilon|c|\norm{\Psi_0}_\infty\ \longrightarrow\ 0.
\end{split}
\end{equation}
The relative diffusion normalization in \eqref{eq:lift} is exactly the one in \eqref{eq:kato}. This is a supremum of integrated absolute values. An integral of timewise supremum norms is stronger and is not asserted.

\emph{Long time.} Fix $a>0$. For $t\ge2a$, insert two smoothing intervals:
\begin{equation}\label{eq:twoSmooth}
e^{-tA}Qf=e^{-aA}e^{-(t-2a)A}Q[e^{-aA}Qf].
\end{equation}
The bracket is in $\HH$ by \eqref{eq:dualsmooth}; the middle factor has norm at most $e^{-\Delta_0(t-2a)}$. The left factor maps $\HH$ boundedly into $C(K)$. Therefore
\begin{equation}\label{eq:longU}
\norm{e^{-tA}Qf}_{C(K)}\le
C_{a,K}e^{-\Delta_0(t-2a)}\norm{e^{-aA}Qf}_2.
\end{equation}
The two terms of the bracket in \eqref{eq:U} must be kept together at large time. Separately integrating them would generally diverge.

\emph{Identification.} In a sector eigenbasis of $A$, write $f_j=\langle e_j,f\rangle$, with $\lambda_j\ge\Delta_0$ for $j\ge1$. The truncated integral has coefficients
\[
\frac{f_j}{\lambda_j}(e^{-\varepsilon\lambda_j}-e^{-T\lambda_j}).
\]
Since $\sum_j|f_j|^2/(1+\lambda_j)<\infty$ and $(1+\lambda)^2/\lambda^2$ is bounded for $\lambda\ge\Delta_0$, dominated convergence in $\F$ identifies its limit with $A_Q^{-1}Qf$. Equations \eqref{eq:shortU} and \eqref{eq:longU} give the same limit locally uniformly, so $U_f$ represents that element. Differentiating the form eigenvalue equation gives $A\Psi_1=-Qf$ with $\Psi_1\perp\Psi_0$. Lemma~\ref{lem:CK} identifies its continuous representative uniquely, proving the result.
\end{proof}

\section{Translated response and its nullspace}\label{sec:response}
Set
\begin{equation}\label{eq:parameters}
\begin{gathered}
k=N+M-2\ge2,\qquad \delta=2\omega_y-k\omega_x>0,\\
r_\alpha(t)=e^{-\omega_\alpha t},\quad
s_\alpha(t)=\frac{1-e^{-2\omega_\alpha t}}{2\omega_\alpha},\\
\Gamma_t(x,y)=\frac{e^{-x^2/(4s_x)-y^2/(4s_y)}}{4\pi\sqrt{s_xs_y}},
\quad D_k=\partial_x^k\partial_y^2.
\end{gathered}
\end{equation}
The inequality for $\delta$ follows from $k\le2(\max\{N,M\}-1)$. Let $A_t(h,z)=(r_xh,r_yz)$ and define
\begin{equation}\label{eq:response}
\cR_kw(h,z)=\int_0^\infty e^{-\delta t}s_x(t)^k
[(D_k\Gamma_t)*w](A_t(h,z))\,dt.
\end{equation}
Derivatives act on the Gaussian, not pointwise on $w$.

\begin{lemma}[Rough response]\label{lem:rough}
Write $C_b^\infty$ for smooth functions with all derivatives, including order zero, bounded. For $w\in\K_2$, \eqref{eq:response} is continuous and finite on every compact displacement set. If $w_\varepsilon=\eta_\varepsilon*w$ for an even smooth compactly supported approximate identity, then $w_\varepsilon\in C_b^\infty$ and $\cR_kw_\varepsilon\to\cR_kw$ in $C(K)$.
\end{lemma}
\begin{proof}
For $0<t\le1$, Gaussian derivative estimates give
\begin{equation}\label{eq:Gaussian}
e^{-\delta t}s_x(t)^k|D_k\Gamma_t(q)|
\le C t^{k/2-1}G_{ct}(q).
\end{equation}
The derivative order is $k+2$; the multiplier $s_x^k$ explains the exponent. On compact $K$, $|A_td-d|\le C_Kt$. Completing the square absorbs this drift in a wider Gaussian. Thus
\begin{equation}\label{eq:responseShort}
\begin{split}
&\sup_{d\in K}\int_0^\varepsilon e^{-\delta t}s_x^k
 |[(D_k\Gamma_t)*w](A_td)|dt\\
&\hspace{3em}\le C_K\varepsilon^{k/2-1}\kappa_w(c_K\varepsilon)\longrightarrow0.
\end{split}
\end{equation}
For $k=2$, only the Kato modulus tends to zero; there is no extra positive power of $\varepsilon$.

A fixed small-time heat integral has a strictly positive lower bound on a fixed ball. Equation \eqref{eq:kato} therefore implies $\sup_a\int_{B(a,1)}|w|<\infty$, after a finite covering if needed. Gaussian derivative convolutions at times bounded away from zero are uniformly bounded, and $\delta>0$ controls the long-time tail. The middle-time integral is continuous, proving the first assertion.

The same local-mass bound makes every derivative of $w_\varepsilon$ bounded for each fixed $\varepsilon$. Moreover $\kappa_{w_\varepsilon}(T)\le\kappa_w(T)$ and $w_\varepsilon\to w$ in $L^1_{\rm loc}$. Split \eqref{eq:response} into short, middle and long times. Use \eqref{eq:responseShort} uniformly on the first, local $L^1$ convergence with Gaussian tail summation on the second, and the uniform local-mass bound on the third. This proves $C(K)$ convergence without requiring global Kato-norm convergence of mollification.
\end{proof}

The displacement OU generator is
\begin{equation}\label{eq:OU}
\cL=\partial_h^2+\partial_z^2-\omega_xh\partial_h-\omega_yz\partial_z.
\end{equation}
Its diffusion coefficient is one: the difference of two independent endpoint Gaussians has variance $2s_\alpha$. For $w\in C_b^\infty$, write $P_t=e^{t\cL}$, so \eqref{eq:response} is $\int e^{-\delta t}s_x^kP_tD_kw\,dt$.

\begin{proposition}[Exact additive nullspace]\label{prop:null}
For $w\in\K_2$, in distributions,
\begin{equation}\label{eq:inverseResponse}
\prod_{j=0}^k(\delta+2j\omega_x-\cL)\cR_kw=k!D_kw.
\end{equation}
Consequently,
\begin{equation}\label{eq:nullspace}
\cR_kw\equiv0\quad\Longleftrightarrow\quad D_kw=0
\quad\Longleftrightarrow\quad w=f(x)+h(y)\ \text{a.e.}
\end{equation}
\end{proposition}
\begin{proof}
The elementary beta integral, for $s,\alpha>0$, is
\begin{equation}\label{eq:beta}
\frac1{\alpha^k}\int_0^\infty e^{-st}(1-e^{-\alpha t})^kdt
=\frac{k!}{s(s+\alpha)\cdots(s+k\alpha)}.
\end{equation}
The invariant probability measure is
\begin{equation}\label{eq:invariantGaussian}
d\gamma(h,z)=\frac{\sqrt{\omega_x\omega_y}}{2\pi}
 e^{-(\omega_xh^2+\omega_yz^2)/2}\,dh\,dz.
\end{equation}
On $L^2(\gamma)$, $-\cL$ is the nonnegative self-adjoint generator with product Hermite eigenvalues $a\omega_x+b\omega_y$~\cite{mpp}. Applying \eqref{eq:beta} with $\alpha=2\omega_x$ gives, for $w_\varepsilon\in C_b^\infty$,
\begin{equation}\label{eq:prod}
\cR_kw_\varepsilon=k!\prod_{j=0}^k
(\delta+2j\omega_x-\cL)^{-1}D_kw_\varepsilon.
\end{equation}
The resolvent product is injective on $L^2(\gamma)$; the additive nullspace belongs to the complete response, including $D_k$ and its stated growth class. Applying the inverse polynomial and passing to distributions using Lemma~\ref{lem:rough} gives \eqref{eq:inverseResponse}.

If $D_kw=0$, then $D_kw_\varepsilon=0$. For fixed $y$, $\partial_y^2w_\varepsilon(x,y)$ is a polynomial of degree at most $k-1$ in $x$. It is bounded and hence independent of $x$. Thus $w_\varepsilon(x,y)-w_\varepsilon(0,y)$ is affine in $y$; boundedness removes its slope. It follows that
\[
w_\varepsilon(x,y)=w_\varepsilon(x,0)+w_\varepsilon(0,y)-w_\varepsilon(0,0).
\]
Passing to distributions yields $\partial_x\partial_yw=0$, which means $w=f(x)+h(y)$ in distributions and almost everywhere. Locally integrable representatives follow by averaging $w$ against unit-mass compact coordinate test functions and subtracting the double average. They have uniformly bounded local one-dimensional $L^1$ masses. Conversely, additive mollifications have zero response, so Lemma~\ref{lem:rough} gives the same for $w$. Together with \eqref{eq:inverseResponse}, this proves \eqref{eq:nullspace}.
\end{proof}
Uniform local mass, not membership in a Gaussian $L^2$ space, excludes polynomial cross terms. The inverse in \eqref{eq:inverseResponse} is differential and unbounded. It does not give stable recovery from noisy response data.

To prove Corollary~\ref{cor:Lp}, suppose $w=f+h\in L^p(\R^2)$. For each fixed shift $a$, $w(x+a,y)-w(x,y)=f(x+a)-f(x)$ is independent of $y$ and lies in $L^p(\R^2)$, so is zero. Distributional translation invariance makes $f$ constant. The same holds for $h$, and the resulting constant $w$ must vanish. Bounded compact support implies both Kato control and finite $L^p$ membership.

\section{From the response to physical seams}\label{sec:cofactor}
We now show that a nonzero value of \eqref{eq:response} supplies a nonzero derivative of the exact ground state at finite configuration geometry. This is essential: a response defined only by coincident spectator limits would not by itself protect a physical path.

\subsection{Finite occupied minors}
In a population of size $n$, put the adjacent longitudinal coordinates $x_i=x_{i+1}=\xi$ and transverse endpoints $y_i=a$, $y_{i+1}=b$, with $a\ne b$. All other longitudinal coordinates are distinct. Delete the second column of the pair and call the remaining coordinates $X_1,\ldots,X_{n-1}$. Put
\begin{equation}\label{eq:cofactors}
\begin{split}
\Delta(X)&=\prod_{p<q}(X_q-X_p),\\
c_j(X)&=(-1)^j\frac{\det[\phi_\ell(X_p)]_{\ell\ne j}}{\Delta(X)},
\quad 0\le j<n,\\
A_i&=(-1)^i\Delta(X)\prod_{a=1}^n\chi_0(y_a),
\end{split}
\end{equation}
where $i$ is one based and the remaining columns retain their order. Let $K_x,K_y$ be the oscillator heat kernels. Summing virtual orbitals first gives the finite cofactor density
\begin{equation}\label{eq:Fnt}
\begin{split}
F_{n,t}[c](x,y)&=\frac{K_x(t;x,\xi)\chi_0(y)}{\sqrt{n!}}\\
&\ \times\left[\frac{K_y(t;y,b)}{\chi_0(b)}-
\frac{K_y(t;y,a)}{\chi_0(a)}\right]\\
&\ \times\sum_{j=0}^{n-1}c_je^{t(\epsilon_j+\nu_0)}\phi_j(x).
\end{split}
\end{equation}
At a double seam, one such pair in each population,
\begin{equation}\label{eq:physical}
\frac{\Psi_1}{A_iA_j}=-\int_0^\infty\iint
F_{N,t}(r)w(r-r')F_{M,t}(r')\,dr\,dr'\,dt.
\end{equation}
Here and below the two cofactor vectors and endpoint sets are understood.

To obtain \eqref{eq:Fnt}--\eqref{eq:physical}, expand the insertion in the heat representation of Lemma~\ref{lem:inverse} into one-particle orbital transitions. A same-population pair leaves the other population's determinant unchanged and zero at its seam. A cross-population pair gives one transition in each determinant. Divide the two seam columns by their transverse ground factors and subtract them. Every transverse-ground transition cancels; all surviving transverse excited orbitals are unoccupied by \eqref{eq:band}. Summing these complete orbital families gives $K_x,K_y$ and the occupied finite minors in \eqref{eq:Fnt}. The scalar $Q$ subtraction is zero because $\Psi_0$ is zero at the double seam. Thus \eqref{eq:physical} evaluates the full all-pair operator; it does not remove same-population interactions from \eqref{eq:H}.

For cofactor vectors in a fixed bounded set and endpoints in a fixed compact set, let $\theta\in\Theta$ collect this geometry and put
\[
J_t(\theta)=\iint |F_{N,t}(r)|\,|w(r-r')|\,|F_{M,t}(r')|\,dr\,dr'.
\]
There are $C,c,\varepsilon_0>0$, depending on these sets, the fixed populations and frequencies, such that
\begin{equation}\label{eq:physicalShort}
\sup_{\theta\in\Theta}\int_0^\varepsilon J_t(\theta)\,dt
\le C\kappa_w(c\varepsilon)\longrightarrow0,
\quad 0<\varepsilon<\varepsilon_0.
\end{equation}
Indeed, the finite-degree longitudinal polynomials are absorbed into widened Mehler Gaussians, while each transverse difference is bounded by its two terms. Thus $J_t$ is bounded by four Gaussian convolutions centered at $A_td_{uv}$, where $d_{uv}=(\xi_N-\xi_M,u-v)$, $u\in\{a_N,b_N\}$ and $v\in\{a_M,b_M\}$. The bound $|A_td_{uv}-d_{uv}|=O_\Theta(t)$ permits a further Gaussian widening to fix each center before the time integral and the Kato supremum are taken. At long time the transverse-ground cancellation gives decay at least
\[
e^{-[\omega_y-(n-1)\omega_x]t}
\]
for each population. Uniform local mass controls the remaining pair integral. These bounds justify Fubini, smooth approximation and finite-cofactor limits in \eqref{eq:physical}. No timewise supremum over all spatial centers is used.

\subsection{The confluent identity}
As $X_p\to\xi$, the finite ratios in \eqref{eq:cofactors} converge to the determinant obtained by replacing columns with $\phi_\ell^{(r)}(\xi)/r!$, $0\le r\le n-2$. No infinite excitation vector is divided before confluence. To compute the limit, expansion of the longitudinal alternant gives
\begin{equation}\label{eq:alternant}
\begin{split}
\sum_jc_j(X)\phi_j(x)
&=(-1)^{n-1}\sqrt{n!}C_n
 e^{-\omega_x(\sum_pX_p^2+x^2)/2}\\
&\qquad\times\prod_{p=1}^{n-1}(x-X_p).
\end{split}
\end{equation}
For $m=n-1$ and $g_x(x)=e^{-\omega_xx^2/2}$, the finite-polynomial transform is
\begin{equation}\label{eq:Hermite}
\begin{split}
e^{t(h_x-\epsilon_0)}[g_x(x)(x-\xi)^m]
&=g_x(x)r_x^{-m}s_x^{m/2}\\
&\quad\times\mathrm{He}_m\left(\frac{x-r_x\xi}{\sqrt{s_x}}\right),
\end{split}
\end{equation}
where $h_x$ is the one-particle oscillator. To verify it, transform the generating function $g_x(x)e^{\lambda(x-\xi)}$. After division by $g_x$, the result is
\[
\exp\left[\lambda(r_x^{-1}x-\xi)-\frac{\lambda^2(r_x^{-2}-1)}{4\omega_x}\right].
\]
Taking $m$ derivatives at $\lambda=0$ gives exactly \eqref{eq:Hermite}. This uses backward evolution only on a finite polynomial subspace. Mehler's formula then combines the forward endpoint kernel with $g_x$ into a Gaussian of mean $r_x\xi$ and variance $s_x$. With Fourier convention $\widehat F(q)=\int e^{-iq\cdot r}F(r)\,dr$, the result is
\begin{equation}\label{eq:Fhat}
\begin{split}
\widehat F_{n,t}^{\xi,\zeta,d}(q)
&=C_ne^{-n\omega_x\xi^2/2}r_x^{-(n-1)}
(is_xq_x)^{n-1}\\
&\ \times e^{-i(r_xq_x\xi+r_yq_y\zeta)}
 e^{-(s_xq_x^2+s_yq_y^2)/2}\\
&\ \times[-2i\sin(r_yq_yd/2)],
\end{split}
\end{equation}
where the transverse endpoints are $\zeta\mp d/2$. In detail, the Fourier transform of the $s_x^{(n-1)/2}\mathrm{He}_{n-1}$-weighted Gaussian gives $(-is_xq_x)^{n-1}$; the sign in \eqref{eq:alternant} changes this to $(is_xq_x)^{n-1}$. The transverse ground transform gives the last sine factor without an extra transverse-center envelope.

Let $B$ be the heat bilinear integral on the right of \eqref{eq:physical} without its minus sign, in the confluent limit with cluster centers $(0,0)$ and $(h,z)$ and widths $d_1,d_2>0$. Then
\begin{equation}\label{eq:rectangle}
\begin{split}
B&=E(h)(-1)^M
\int_{-d_1/2}^{d_1/2}\int_{-d_2/2}^{d_2/2}
\cR_kw(h,z+v-u)\,dv\,du,\\
E(h)&=C_NC_Me^{-M\omega_xh^2/2}>0.
\end{split}
\end{equation}
In particular, $\Psi_1/(A_iA_j)$ converges to $-B$.

For completeness, first take even Schwartz $w(r)=\int e^{iq\cdot r}\mu(dq)$, with the Fourier normalization included in $\mu$. Contracting \eqref{eq:Fhat} gives longitudinal phase $i^{M-N}$, weight $r_x^{-k}s_x^k$, pair Gaussian $e^{-s_xq_x^2-s_yq_y^2}$ and the product $4\sin(r_yq_yd_1/2)\sin(r_yq_yd_2/2)$. Meanwhile
\begin{equation}\label{eq:rectFourier}
\begin{split}
&\int_{-d_1/2}^{d_1/2}\int_{-d_2/2}^{d_2/2}
 e^{-ir_yq_y(v-u)}\,dv\,du\\
&\hspace{2em}=\frac{4\sin(r_yq_yd_1/2)\sin(r_yq_yd_2/2)}{r_y^2q_y^2}.
\end{split}
\end{equation}
The phase ratio $i^{M-N}/(-i)^{k+2}=(-1)^M$ and $r_x^{-k}r_y^2=e^{-\delta t}$ give \eqref{eq:rectangle}. The same formula extends first to $C_b^\infty$ by smooth compact cutoffs and Gaussian domination, then to $\K_2$ by Lemma~\ref{lem:rough} and the uniform bounds for \eqref{eq:physical}. Separate-coordinate reflection symmetry was not used.

\subsection{Finite witnesses before the coupling limit}\label{sec:witness}
If $w$ is nonadditive, Proposition~\ref{prop:null} gives a point $(h,z)$ with $\cR_kw(h,z)\ne0$. Continuity fixes positive widths $d_1,d_2$ for which \eqref{eq:rectangle} is nonzero. For a zero-based adjacent pair $i,i+1$ in a population of size $n$, put
\begin{equation}\label{eq:spacing}
x_a=\xi+\varepsilon\bigl(a-i-\mathbf1_{\{a>i\}}\bigr),
\quad a=0,\ldots,n-1.
\end{equation}
Only the chosen pair ties; all other coordinates are distinct. Use $\xi=0$ and $\xi=h$ in the two populations. For every independent adjacent-pair choice, the finite normalized physical derivative $\Psi_1/(A_iA_j)$ converges to the same nonzero $-B$. It is enough to retain the $N+M-3$ choices in the star family described below. A single sufficiently small but \emph{fixed nonzero} $\varepsilon$ makes every retained physical derivative nonzero. Transverse spectator coordinates can be chosen to avoid unwanted spatial coincidences, and small adjustments preserve nonvanishing by continuity. These choices precede $g\to0$.

\begin{figure*}[t]
\centering\includegraphics[width=\textwidth]{response.pdf}
\caption{A value or a slice cannot test the additive nullspace. Both panels plot $\cR_2w(h,z)$ for $N=M=2$, $\omega_x=1$, $\omega_y=3$. (a) The signed Gaussian mixture $w=e^{-|r|^2}-c e^{-|r|^2/4}$, $c\simeq4.9058318214$, has a quadrature-constructed centered zero (hollow marker), not an exact numerical certification. (b) The nonnegative interaction $w=1+\sin(0.7x)\sin(1.2y)$ has an analytically zero entire $z=0$ slice (dashed line), yet a nonzero off-axis response. The marked point $(0.8,0.4)$ has independently checked responses approximately $-0.00201927$ and $0.000285604$, respectively. These are response diagnostics, not eigenfunction or nodal-domain plots.}\label{fig:response}
\end{figure*}

\section{Finite paths and exact topology}\label{sec:topology}
At each finite witness the only longitudinal ties are the chosen two pairs. In local longitudinal normal coordinates $u,v$, \eqref{eq:psi0} reads
\begin{equation}\label{eq:crossing}
\Psi_0=a(u,v,Z)uv,\quad a(0,0,Z)\ne0,
\quad\Psi_1(0,0,Z)\ne0.
\end{equation}
Here $Z$ collects all other coordinates. Continuity fixes a neighborhood in which $a$ and $\Psi_1$ keep their nonzero signs. Choose $u=v$ or $u=-v$ so that the sign of $\Psi_0$ on its two half-diagonals agrees with $g\Psi_1$. Swapping the transverse endpoints of one seam pair is, at the tie, a label transposition. It reverses $\Psi_1$ by antisymmetry but leaves the original chamber signs unchanged, since the transverse ground factors are positive. Thus either prescribed opening is available for either sign of $g$. After choosing the transverse orientation, fix its neighborhood and diagonal; the sign reversal is asserted only at the seam, not along the whole off-seam path.

By Lemma~\ref{lem:CK}, a sufficiently small common $|g|$ makes the compact remainder smaller than $|g|$ times half the lower bound for $|\Psi_1|$. The selected diagonal has no zero, including its center. Fix one reference point $R_*$ in a base ordering chamber and use its permutation images as the reference points in the other chambers. Connect each diagonal's ends inside the corresponding original chambers to these points. Each connector is compact and $|\Psi_0|$ has a positive minimum there, so uniform convergence protects it. Only finitely many witnesses and connectors are needed; taking the minimum of their thresholds protects all of them simultaneously.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{opening.pdf}
\caption{Local model of a selected double-seam opening. The black curves are $uv+\sigma=0$. At $\sigma=0$ the axes separate four planar sectors; at $\sigma>0$ the positive diagonal joins the two positive sectors through the origin. This is a schematic two-dimensional slice, not the full many-body nodal surface. The brown diagonal is the protected path. The complementary sign opening uses the endpoint orientation in the proof, which protects an analogous finite path by compact $C(K)$ control. The scalar value $\sigma=0.22$ is not a physical coupling estimate.}\label{fig:opening}
\end{figure}

Let $s_i$ and $t_j$ denote adjacent transpositions in $S_N$ and $S_M$. First consider the full family of paired adjacent exchanges $(s_i,t_j)$. These elements generate
\begin{equation}\label{eq:group}
K_+=\{(p,q)\in S_N\times S_M:\sgn(p)\sgn(q)=1\}.
\end{equation}
Indeed products with a common second factor generate $A_N\times\{1\}$, and products with a common first factor generate $\{1\}\times A_M$. One odd--odd generator supplies the remaining coset. This also covers populations of two, whose alternating groups are trivial. Matched pairs alone would not suffice. However, the star subset
\[
 \{(s_i,t_1):1\le i<N\}\cup
 \{(s_1,t_j):2\le j<M\}
\]
has $N+M-3$ members and generates the same group, since
\begin{equation}\label{eq:star}
 (s_i,t_j)=(s_i,t_1)(s_1,t_1)(s_1,t_j).
\end{equation}
Thus only its witnesses need be retained in Section~\ref{sec:witness}. This is a sufficiency reduction, not a minimality theorem or a uniform improvement of the coupling threshold.

Let $\Omega$ be the domain of the reference point. Each generator preserves its sign and connects the reference point to its image, so its action fixes $\Omega$. The same holds for $K_+$. This proves a large stabilizer but does not by itself exclude remote nodal pockets. The ground-state argument below supplies that final step.

\begin{lemma}[Nodal restriction and tiling]\label{lem:tiling}
For the continuous sector ground state $\Psi_g$, the permutation images of any nodal domain exhaust all its nodal domains.
\end{lemma}
\begin{proof}
Let $U$ be the union of the images of a chosen domain under $S_N\times S_M$, and set $v=\Psi_g\mathbf1_U$. A continuous $H^1$ function can be restricted to any union of its nodal domains with zero extension: the result is in $H^1$ and has weak gradient $\mathbf1_U\nabla\Psi_g$. To see the relevant approximation, on selected positive components use $(\Psi_g-\varepsilon)_+$, on selected negative components use $-(-\Psi_g-\varepsilon)_+$, and set zero elsewhere. These functions glue across zero boundaries, have gradients bounded by $|\nabla\Psi_g|$, and converge in $H^1$ as $\varepsilon\downarrow0$, with compact cutoffs if needed. The Sobolev gradient vanishes almost everywhere on the zero level set. This proves the restriction claim.

The harmonic and $|V|$ form integrals of $v$ are finite by restriction. The set $U$ is permutation invariant, so $v$ belongs to the same antisymmetric form domain. Testing the weak eigenvalue equation with $v$ and using locality yields
\[
q_g[v]=q_g(\Psi_g,v)=E_g\langle\Psi_g,v\rangle=E_g\norm{v}_2^2.
\]
Thus $v$ is a sector ground state. Simplicity forces it to be proportional to $\Psi_g$. It already equals $\Psi_g$ on a nonempty open domain, so it cannot omit any other open nonzero domain. This is the form-domain version of Ceperley's tiling argument~\cite{ceperley}.
\end{proof}
Since $K_+$ has index two, the orbit of $\Omega$ has at most two domains. A transposition in either population sends a nonzero value to its negative; continuity forces at least two domains. Lemma~\ref{lem:tiling} excludes any others. This proves the nonadditive part of Theorem~\ref{thm:main}.

\section{The additive branch}\label{sec:additive}
If $w=f(x)+h(y)$, Proposition~\ref{prop:null} supplies representatives with uniformly bounded local one-dimensional $L^1$ masses. They are one-dimensional Kato functions: the integrated heat kernel on a unit neighborhood is bounded by $C\sqrt{T}$, and Gaussian summation controls the tails. Inversion symmetry permits even representatives. For example, $f(-x)-f(x)$ and $h(y)-h(-y)$ must be equal constants, which vanish on applying inversion twice or averaging.

The full Hamiltonian separates exactly as $H_x(g)+H_y(g)$. On one product longitudinal ordering wedge $W$, the Dirichlet ground state of $H_x(g)$ is strictly positive by positivity improvement of the killed Brownian semigroup. Restriction to $W$, multiplied by $\sqrt{N!M!}$, is a unitary equivalence between the permutation-antisymmetric longitudinal closed form and its Dirichlet form on $W$. Indeed, antisymmetric $H^1$ functions have zero traces on the ordering hyperplanes; conversely, signed reflection of a function in $H^1_0(W)$ gives an antisymmetric $H^1$ function, with the same form after normalization. This form-level equivalence requires no pointwise normal derivatives. The resulting continuous antisymmetric ground-state extension has the longitudinal ordering walls and no additional domains. The unrestricted transverse ground state of $H_y(g)$ is strictly positive and invariant under each population's permutations. Their product is a sector eigenfunction. At zero coupling it is $\Psi_0$, so isolation and continuation identify it with the exact sector ground branch for sufficiently small $|g|$. The positive transverse factor cannot change its nodal set. Hence the number of domains is exactly $N!M!$, completing Theorem~\ref{thm:main}.

This is a construction of the ground branch, not a claim that every separately antisymmetric state factors into $x$ and $y$ functions. Nor is its identification with the sector ground asserted for arbitrary strong coupling.

\begin{table*}[t]
\centering\small
\begin{tabular}{@{}lllrrrr@{}}
\toprule
Populations & $(\omega_x,\omega_y)$ & All-pair interaction $w(x,y)$ & $\rho$ & $b$ & $a$ & Certified $|g|$\\
\midrule
$N=M=2$ & $(1,2)$ & $\cos x\cos y$ & $1/24$ & $1/4000$ & $1/(1.2\cdot10^8)$ & $0<|g|\le10^{-11}$\\
$N=M=2$ & $(1,2)$ & $e^{-x^2-y^2}$ & $1/24$ & $1/16000$ & $1/(4.8\cdot10^8)$ & $0<|g|\le10^{-12}$\\
$N=2,M=3$ & $(1,3)$ & $e^{-x^2-y^2}$ & $1/40$ & $1/200000$ & $1/(2\cdot10^{12})$ & $0<|g|\le10^{-16}$\\
\bottomrule
\end{tabular}
\caption{Analytically closed examples, in oscillator units $\hbar=m=1$. The radius $\rho$ controls the sector spectral projection, $b$ is a signed first-order margin along every opening diagonal, and $a$ is a zero-coupling minimum along every connector. All pair sums include same-population pairs. The exact state has two labeled domains throughout each nonzero interval, for both signs, compared with four, four and twelve domains at zero. These are deliberately conservative sufficient bounds, not optimal transition values. The first interval also applies to $1+\cos x\cos y$, which adds only $6gI$.}\label{tab:certificates}
\end{table*}

\section{A finite-coupling certificate}\label{sec:quantitative}
The qualitative proof fixes finite geometry before shrinking the coupling. For bounded $w$ the following estimate makes its analytic perturbation step explicit. In this section $\Delta=\Delta_0$ from \eqref{eq:gap}, $Q=I-|\Psi_0\rangle\langle\Psi_0|$, and all spectral projections and gaps refer to the separately antisymmetric sector $\HH$.

\begin{proposition}[Explicit sup-norm Taylor bounds]\label{q4:prop:remainder}
Suppose the real inversion-even pair function $w$ is bounded, and choose $B>0$ with $\norm{V}_\infty\le B$. Put
\[
\begin{gathered}
 \rho=\frac{\Delta}{4B},\qquad \mathcal M=2e^{t(E_0+\Delta/2)}h_t,\\
 h_t=\prod_{\alpha\in\{x,y\}}
 \left(\frac{\omega_\alpha}{2\pi\sinh(2\omega_\alpha t)}\right)^{L/4}.
\end{gathered}
\]
for any fixed $t>0$. An upper bound for $\mathcal M$ may replace its displayed value. Let $\Pi(z)$ be the Riesz projection about $E_0$, and set $\Phi_z=\Pi(z)\Psi_0$. For real $|g|\le\rho/2$, $\Phi_g$ is a positive multiple of the exact real sector ground state, its gap is at least $3\Delta/4$, and
\begin{align}
 \Psi_1&=-(H_0-E_0)_Q^{-1}QV\Psi_0,\label{q4:eq:first}\\
 \norm{\Psi_1}_\infty&\le\mathcal M/\rho,\nonumber\\
 \norm{\Phi_g-\Psi_0-g\Psi_1}_\infty
 &\le \frac{2\mathcal M}{\rho^2}g^2,\label{q4:eq:remainder}\\
 \norm{\Phi_g-\Psi_0}_\infty&\le\frac{2\mathcal M}{\rho}|g|.\nonumber
\end{align}
The bounds hold globally on labeled configuration space.
\end{proposition}
\begin{proof}
On $|\lambda-E_0|=\Delta/2$, the sector resolvent of $H_0$ has norm at most $2/\Delta$. A Neumann series for $H_0+zV$ gives
\[
 \norm{\Pi(z)}\le\frac{\Delta/2}{\Delta/2-|z|B}\le2\qquad(|z|\le\rho).
\]
The projection has rank one. Normal-operator spectral inclusion places the perturbed spectrum within distance $|z|B$ of $\operatorname{spec}(H_0)$. In the disk bounded by this contour, only the disk about $E_0$ can occur, so $|E(z)-E_0|\le|z|B$.

The harmonic kernel identity gives $\norm{e^{-tH_0}}_{2\to\infty}=h_t$ on full space. Bounded-potential Feynman--Kac domination, valid also for complex $z$, gives
\[
 |e^{-t(H_0+zV)}u|\le e^{t|z|B}e^{-tH_0}|u|.
\]
Consequently
\[
\begin{aligned}
 \norm{\Phi_z}_\infty
 &=\norm{e^{tE(z)}e^{-t(H_0+zV)}\Pi(z)\Psi_0}_\infty\\
 &\le2e^{t(E_0+2\rho B)}h_t=\mathcal M.
\end{aligned}
\]
Both the eigenvalue estimate and the semigroup estimate contribute a factor $e^{t\rho B}$. Bounded occupation moments give holomorphy as an $L^2\to L^\infty$ map; positive-time continuity and uniform Taylor convergence supply $C_b$ representatives. Thus $\Phi_z$ is $C_b$-valued holomorphic on a neighborhood of the closed $\rho$ disk. Cauchy's estimate and a geometric series prove \eqref{q4:eq:first}--\eqref{q4:eq:remainder}. Differentiating the projection gives the stated $\Psi_1$, with $\langle\Psi_0,\Psi_1\rangle=0$.

For real $|g|\le\rho/2$, min--max gives a gap at least $\Delta-2|g|B\ge3\Delta/4$, and the resolvent difference bound gives $\norm{\Pi(g)-\Pi(0)}\le1/3$. Hence $\Pi(g)\Psi_0\ne0$ and it is the positive-overlap ground branch. It need not have unit norm; its nodes are unchanged by that scalar choice.
\end{proof}

\begin{proposition}[Finite geometric certificate]\label{q4:prop:certificate}
Fix a finite family of joint exchanges generating the total-sign-even permutation kernel. For each sign of $g$, suppose fixed physical opening diagonals and compact connectors have been chosen as in the qualitative proof. In consistent sign conventions, suppose the diagonals satisfy $\sigma\Psi_0\ge0$ and $\sigma\sgn(g)\Psi_1\ge b>0$, and all connectors satisfy $\sigma\Psi_0\ge a>0$. With the constants of Proposition~\ref{q4:prop:remainder}, every
\[
 0<|g|\le
 \min\left\{\frac\rho2,\frac{b\rho^2}{4\mathcal M},\frac{a\rho}{4\mathcal M}\right\}
\]
has exactly two labeled nodal domains.
\end{proposition}
\begin{proof}
On a diagonal the signed exact state is at least
$b|g|-2\mathcal Mg^2/\rho^2\ge b|g|/2>0$.
On a connector it is at least $a-2\mathcal M|g|/\rho\ge a/2>0$.
The protected exchanges stabilize the reference nodal domain under the total-sign-even kernel. Ground-state tiling gives at most two domains, and antisymmetry gives at least two. These are precisely the path and tiling arguments of Section~\ref{sec:topology}; a gap bound alone would not suffice.
\end{proof}

For arbitrary populations, the margins and finite geometry in Proposition~\ref{q4:prop:certificate} are substantive inputs, not outputs of the projection estimate. The star family in \eqref{eq:star} may be used.

\section{Closed four-particle intervals}\label{sec:four}

\begin{theorem}[Explicit four-particle intervals]\label{q4:thm:examples}
Take $N=M=2$, $\omega_x=1$ and $\omega_y=2$, in oscillator units. The exact separately antisymmetric ground state of the all-pair Hamiltonian has exactly two labeled nodal domains in each of the following cases:
\begin{enumerate}
\item $w(x,y)=\cos x\cos y$ and $0<|g|\le10^{-11}$;
\item $w(x,y)=e^{-x^2-y^2}$ and $0<|g|\le10^{-12}$.
\end{enumerate}
The first conclusion also holds for $w(x,y)=1+\cos x\cos y$. At $g=0$ all three examples have four domains. These intervals are conservative sufficient bounds, not transition values or estimates of practical transport.
\end{theorem}

\begin{proof}
Here $E_0=8$, $\Delta=1$, and $B=6$ is valid for the two nonconstant potentials, so $\rho=1/24$. At $t=1/4$,
\[
 h_t=\frac1{2\pi^2\sinh(1/2)\sinh1}<\frac19,
 \qquad 2e^{17/8}h_t<4.
\]
We use $\mathcal M=4$, giving the uniform constants
\[
\begin{gathered}
 \norm{\Psi_1}_\infty\le96,\qquad |g|\le1/48,\\
 \norm{\Phi_g-\Psi_0-g\Psi_1}_\infty\le4608g^2,\\
 \norm{\Phi_g-\Psi_0}_\infty\le192|g|.
\end{gathered}
\]
The elementary bound $e^{17/8}<e^{5/2}<18$ suffices for $\mathcal M<4$.

\paragraph{Paths.}
The exact unperturbed function is
\[
 \Psi_0(R)=\frac2{\pi^2}(x_2-x_1)(x_4-x_3)
 e^{-\sum x_a^2/2-\sum y_a^2}.
\]
For width $d$, let $R_d(s)$ have longitudinal coordinates
$(-s/2,s/2,-s/2,s/2)$ and transverse coordinates
$(-d/2,d/2,-d/2,d/2)$. Let $R_d^{\rm rev}(s)$ reverse the first two transverse coordinates only. On both diagonals,
\[
 \Psi_0(R(s))=\frac2{\pi^2}s^2e^{-s^2/2-d^2}\ge0.
\]
At $s=0$, the transverse reversal is the first population's label transposition and reverses $\Psi_1$. The calculations below show $\Psi_1(R_d(0))<0$. Use $R_d$ for $g<0$ and $R_d^{\rm rev}$ for $g>0$.

For $|s|\le r$, join each endpoint to the corresponding $y=0$ configuration by linearly shrinking all transverse coordinates. The two $y=0$ endpoints are one reference point and its joint transposition $(12)(34)$. Along either connector,
\begin{equation}\label{q4:eq:connector-min}
 \Psi_0\ge\frac2{\pi^2}r^2e^{-r^2/2-d^2}>\frac{r^2}{30}
 \qquad(r<1,\ d\le1),
\end{equation}
using $2/\pi^2>1/5$ and $e^{3/2}<6$.

\paragraph{Physical seam margins.}
Put $s_x=(1-e^{-2t})/2$, $s_y=(1-e^{-4t})/4$, and $r_y=e^{-2t}$. The finite physical seam identity, with no spectator limit for $N=M=2$, reads
\begin{equation}\label{q4:eq:finite-seam}
 -\Psi_1(R_d(0))=\frac2{\pi^2}e^{-d^2}
 \int_{-d/2}^{d/2}\int_{-d/2}^{d/2}\cR_2w(0,v-u)\,dv\,du.
\end{equation}
For $w=\cos x\cos y$ and $d=1$,
\[
 \cR_2w(0,z)=\int_0^\infty e^{-2t}s_x^2e^{-s_x-s_y}\cos(r_yz)\,dt.
\]
On $|z|\le1$ the cosine is at least $1/2$, $s_x+s_y\le3/4$, and
$\int_0^\infty e^{-2t}s_x^2dt=1/24$. Hence
\begin{equation}\label{q4:eq:cos-seam}
 -\Psi_1(R_1(0))\ge\frac{e^{-7/4}}{24\pi^2}>\frac1{2000}.
\end{equation}
The final rational bound follows already from $e^{7/4}<e^2<8$ and $\pi^2<10$.

For $w=e^{-x^2-y^2}$ take $d=1/2$. Set $a_t=1+4s_x\le3$ and $b_t=1+4s_y\le2$. Direct Gaussian convolution gives
\[
 (\partial_x^2\partial_y^2\Gamma_t*w)(0,q)
 =\frac4{a_t^{3/2}b_t^{3/2}}
   \left(1-\frac{2q^2}{b_t}\right)e^{-q^2/b_t}.
\]
For $q=r_yz$, $|z|\le1/2$, this is at least $(2/15)e^{-1/4}$, since $a_t^{3/2}b_t^{3/2}\le6\sqrt6<15$. Equation~\eqref{q4:eq:finite-seam}, the time integral $1/24$, and rectangle area $1/4$ yield
\begin{equation}\label{q4:eq:gaussian-seam}
 -\Psi_1(R_{1/2}(0))\ge\frac{e^{-1/2}}{360\pi^2}>\frac1{8000}.
\end{equation}
Here $\sqrt e<2$ and $\pi^2<10$ suffice. No quadrature enters either lower bound.

\paragraph{Curvature bounds on the actual diagonals.}
Let $D$ denote differentiation in the unit longitudinal direction
$v=(-1/2,1/2,-1/2,1/2)$ and put $f=QV\Psi_0=(V-c)\Psi_0$, $|c|\le6$. Then $\norm f_2\le6$. With
$q=((x_2-x_1)+(x_4-x_3))/2$ and $p=((x_2-x_1)-(x_4-x_3))/2$, one has $D=\partial_q$. The derivative polynomials of $(q^2-p^2)e^{-(q^2+p^2)/2}$ are
\[
 2q-q^3+qp^2,\qquad
 2-5q^2+p^2+q^4-q^2p^2.
\]
Gaussian monomial maxima give
\[
 \norm{\Psi_0}_\infty<1/4,\qquad
 \norm{D\Psi_0}_\infty<2,\qquad
 \norm{D^2\Psi_0}_\infty<4.
\]
Exactly four pair differences have nonzero $v_a-v_b$, each of magnitude one. For the periodic potential, $\norm{DV}_\infty\le4$ and $\norm{D^2V}_\infty\le4$; for the Gaussian, these bounds are $4$ and $8$. The product rule therefore gives
\[
 \norm f_\infty\le3,\quad \norm{Df}_\infty\le25,\quad
 \norm{D^2f}_\infty\le
 \begin{cases}65&\text{periodic},\\66&\text{Gaussian}.\end{cases}
\]

For completeness, the kernel estimates closing the spatial neighborhood are explicit. Write $S_t=e^{-tH_0}$. The integrated Mehler representation is
$S_tf(R)=m_t(R)\mathbb E[f(T_tR+Z_t)]$, where longitudinal means are contracted by $\operatorname{sech}t$, their conditional variance is $\tanh t$, and
$m_t$ includes $e^{-\tanh(t)|X|^2/2}$. Twice differentiating gives
\[
 \norm{D^2S_tf}_\infty\le
 \norm{D^2f}_\infty+2\norm{Df}_\infty+2\norm f_\infty.
\]
The inequalities $m_t|v\cdot X|\le(e\tanh t)^{-1/2}$ and
$m_t|v\cdot X|^2\le2/(e\tanh t)$ bound the product-rule terms.

A second kernel estimate is
\[
 \norm{D^2S_\tau}_{\infty\to\infty}\le3+2/\tau.
\]
Indeed the conditional longitudinal score has mean $-\tanh(\tau)(v\cdot X)$, variance $1/[\sinh\tau\cosh\tau]$, and second log-derivative $-\coth\tau$. Bounding its absolute second derivative by the score's second moment plus $\coth\tau$ proves the displayed estimate.

Split the reduced inverse
$\Psi_1=-\int_0^\infty e^{-t(H_0-E_0)}f\,dt$ at $a=1/4$. The short-time part is at most $121(9/4)$ or $122(9/4)$, respectively. Since $h_{1/8}\le4/9$, splitting the smoothing interval $a$ in half gives
\[
 \norm{D^2e^{-a(H_0-E_0)}}_{2\to\infty}
 \le9\cdot19\cdot(4/9)=76.
\]
On $Q\HH$ the remaining factor decays at rate $\Delta=1$, so the integrated long-time contribution is at most $76\norm f_2/\Delta\le456$. Consequently
\[
 \norm{D^2\Psi_1}_\infty<
 \begin{cases}730&\text{(periodic)},\\740&\text{(Gaussian)}.\end{cases}
\]
All differentiations are justified by the smooth bounded source derivatives and the integrable estimates just supplied.

Simultaneous reflection of all longitudinal coordinates preserves $H_0$, $V$, and $\Psi_0$. It therefore preserves $\Psi_1$. Both diagonal restrictions are even in $s$, so their first derivatives at zero vanish. Their changes from the seam values are bounded by $365s^2$ and $370s^2$, respectively.

\paragraph{Rational budgets.}
For the periodic case choose
\[
\begin{gathered}
 r=1/2000,\qquad b=1/4000,\\
 a=r^2/30=1/120000000.
\end{gathered}
\]
Then $365r^2<(1/2000)/2$, so \eqref{q4:eq:cos-seam} gives the whole-diagonal margin $b$. For the Gaussian choose
\[
\begin{gathered}
 r=1/4000,\qquad b=1/16000,\\
 a=r^2/30=1/480000000.
\end{gathered}
\]
Then $370r^2<(1/8000)/2$, so \eqref{q4:eq:gaussian-seam} gives its whole-diagonal margin. Connector margins follow from \eqref{q4:eq:connector-min}.

For $t_{\max}=10^{-11}$ and $10^{-12}$ respectively, direct rational arithmetic verifies
\[
 t_{\max}<1/48,\qquad 4608t_{\max}<b/2,\qquad192t_{\max}<a/2.
\]
Proposition~\ref{q4:prop:certificate} proves both claims, including their interval endpoints. For $1+\cos x\cos y$, the added pair constant shifts the Hamiltonian by $6gI$ and leaves every eigenvector unchanged. Finally $g=0$ has $2!2!=4$ chambers by the unperturbed determinant formula.
\end{proof}

\section{The five-particle certificate}\label{sec:five}
\begin{theorem}\label{q5:thm:five}
Let $N=2$, $M=3$, $\omega_x=1$, $\omega_y=3$, and
\[
 H_g=\sum_{a=1}^5\left[-\frac12\Delta_a+
       \frac{x_a^2+9y_a^2}{2}\right]
       +g\sum_{a<b}e^{-(x_a-x_b)^2-(y_a-y_b)^2}.
\]
The exact ground state in the separately antisymmetric sector has exactly two labeled nodal domains for every real
\[
                  0<|g|\le10^{-16}.
\]
At $g=0$ it has $2!3!=12$ domains. The bound is a conservative sufficient interval in the displayed oscillator units, not an optimal threshold or a practical-coupling estimate.
\end{theorem}

\subsection{Normalization and a bounded-potential remainder}
Write $X=(x_1,\ldots,x_5)$ and $Y=(y_1,\ldots,y_5)$. The normalized unperturbed state is
\begin{equation}\label{q5:eq:psi0five}
 \Psi_0(X,Y)=K P(X)e^{-|X|^2/2-3|Y|^2/2},\qquad
 K=\frac{\sqrt2\,3^{3/4}}{\pi^{5/2}},
\end{equation}
where
\[
 P(X)=(x_2-x_1)(x_4-x_3)(x_5-x_3)(x_5-x_4).
\]
Indeed $C_2=\pi^{-1/2}$, $C_3=\sqrt{2/3}\,\pi^{-3/4}$, and the five transverse ground factors contribute $(3/\pi)^{5/4}$. Equivalently, for independent longitudinal $N(0,1/2)$ variables, $\mathbb E P^2=3/2$ verifies the normalization by direct Gaussian integration. Elementary bounds give
\begin{equation}\label{q5:eq:Kbounds}
                  \frac1{10}<K<\frac14.
\end{equation}
For example $K^2=6\sqrt3/\pi^5>6/400>1/100$ and $K^2<12/243<1/16$.

The sector ground energy and gap are $E_0=14$ and $\Delta=1$, while $\norm V_\infty\le B=10$. Apply Proposition~\ref{q4:prop:remainder} with its projected eigenvector normalization $\Phi_z=\Pi(z)\Psi_0$. In the present example, at $t=1/4$, $h_t\le\pi^{-5/2}<1/15$ and $e^{29/8}<e^4<60$. Therefore we may use
\begin{equation}\label{q5:eq:fiveconstants}
\begin{gathered}
 \rho=\frac1{40},\qquad\mathcal M=8,\qquad\norm{\Psi_1}_\infty\le320,\\
 \norm{\Phi_g-\Psi_0-g\Psi_1}_\infty\le25600g^2,\\
 \norm{\Phi_g-\Psi_0}_\infty\le640|g|.
\end{gathered}
\end{equation}
for $|g|\le1/80$.

\subsection{The exact finite-spectator response}
Place the first population at $x_1=x_2=0$ and the second at $(x_3,x_4,x_5)=(h,h,h+\varepsilon)$, with nonzero fixed $\varepsilon$. Use transverse coordinates $(-d/2,d/2,-d/2,d/2,0)$. Denote this seam by $S(h,\varepsilon,d)$. The other adjacent witness is its even cyclic relabeling in the second population:
\[
 (x_3,x_4,x_5)=(h+\varepsilon,h,h),\qquad
 (y_3,y_4,y_5)=(0,-d/2,d/2).
\]
For that ordering the spectator is to the left when $\varepsilon<0$.

Put
\[
\begin{gathered}
 r=e^{-t},\quad q=e^{-3t},\quad W_t=\Gamma_t*w,\\
 s=\frac{1-e^{-2t}}2,\qquad u=\frac{1-e^{-6t}}6,
\end{gathered}
\]
where $\Gamma_t$ is the centered pair Gaussian of coordinate variances $2s,2u$. For $m=2,3$ write
\[
 \cR_m(h,z)=\int_0^\infty e^{-(6-m)t}s^m
 (\partial_x^m\partial_y^2W_t)(rh,qz)\,dt.
\]
In particular $\cR_3$ has weight $e^{-3t}$, whereas $\cR_2$ has weight $e^{-4t}$.

\begin{lemma}[Finite physical identity]\label{q5:lem:finite}
For the smooth separately even Gaussian interaction, either adjacent ordering above satisfies
\begin{equation}\label{q5:eq:finiteidentity}
\begin{split}
 -\Psi_1(S(h,\varepsilon,d))
 &=K e^{-[2h^2+(h+\varepsilon)^2+3d^2]/2}\varepsilon\,I,\\
 I&=\int_{-d/2}^{d/2}\int_{-d/2}^{d/2}
 \bigl[-\cR_3(h,v-u_0)\\
 &\hspace{4.4em}+\varepsilon\cR_2(h,v-u_0)\bigr]\,dv\,du_0.
\end{split}
\end{equation}
This is an exact finite-spacing formula, not an expansion in $\varepsilon$.
\end{lemma}
\begin{proof}
The full oscillator vacuum energy is $10$ and $P$ has degree four. Ground-state transformation of the heat insertion gives
\[
\begin{aligned}
 &e^{tE_0}e^{-tH_0}(V\Psi_0)(S)\\
 &\quad=K e^{-|X_S|^2/2-3|Y_S|^2/2}e^{4t}\mathbb E[P(Z)V(Z,T)],
\end{aligned}
\]
where the coordinates of $Z$ are independent Gaussians of means $rX_S$ and variance $s$, and those of $T$ have means $qY_S$ and variance $u$. The reduced-inverse subtraction vanishes at the double seam because $\Psi_0(S)=0$.

Same-population insertions leave an untouched determinant whose mean is zero. Cross pairs involving the spectator also vanish because the selected tied longitudinal pair remains exchangeable. Thus only four cross pairs survive in this evaluation of the full ten-pair operator.

Let $Z_i,Z_j$ now denote centered selected variables in the first and second populations and put $E=r\varepsilon$. Conditional expectation of the first determinant is $\alpha_iZ_i$, where $\alpha_1=-1$, $\alpha_2=1$. Conditional expectation of the second determinant is
\[
 \beta_jE(Z_j^2-EZ_j-s),\qquad \beta_3=1,\quad\beta_4=-1.
\]
For example, independent $A\sim N(0,s)$ and $B\sim N(E,s)$ satisfy
\[
 \mathbb E[(A-z)(B-z)(B-A)]=E(z^2-Ez-s).
\]
Gaussian integration by parts gives
\[
 \mathbb E[Z_i(Z_j^2-s)w]=s^3\partial_x^3W_t,\qquad
 \mathbb E[Z_iZ_jw]=-s^2\partial_x^2W_t,
\]
evaluated at longitudinal displacement $-rh$. The four transverse signs satisfy
\[
\begin{aligned}
 &\sum_{i,j}\alpha_i\beta_jF(q(y_i-y_j))\\
 &\quad=q^2\int_{-d/2}^{d/2}\int_{-d/2}^{d/2}F''(q(v-u_0))\,dv\,du_0.
\end{aligned}
\]
Now $e^{4t}Eq^2=\varepsilon e^{-3t}$, and the second longitudinal term contains one further factor $E$, changing its rate to $e^{-4t}$. The third x derivative changes sign under $h\mapsto-h$ while the second does not. Integrating the heat insertion proves \eqref{q5:eq:finiteidentity}. The other ordering is an even cyclic relabeling, so the same formula applies with its signed $\varepsilon$.

An occupied-minor check gives the same normalization. The finite size-three polynomial is $(x-h)^2-\varepsilon(x-h)$; its backward finite Hermite transform is
\[
 r^{-2}[(x-rh)^2-s]-\varepsilon r^{-1}(x-rh).
\]
The corresponding cofactor Fourier factor contains
\[
 C_3e^{-[2h^2+(h+\varepsilon)^2]/2}
 [r^{-2}(is k_x)^2+\varepsilon r^{-1}(is k_x)],
\]
multiplied by the common Gaussian phase and transverse difference. The cofactor prefactors of Section~\ref{sec:cofactor} have product $\varepsilon$ times the five transverse ground factors. This recovers the coefficient $K\varepsilon$ and both terms of \eqref{q5:eq:finiteidentity}.
\end{proof}

Take $h=0$, $\varepsilon=1$ for the first adjacent tie, $\varepsilon=-1$ for the second, and $d=1/2$. Odd x parity makes $\cR_3(0,z)=0$, but the finite physical response is
\begin{equation}\label{q5:eq:mu}
\begin{split}
 \mu&:=-\Psi_1(S(0,\pm1,1/2))\\
 &=K e^{-7/8}\int_{-1/4}^{1/4}\int_{-1/4}^{1/4}
              \cR_2(0,v-u_0)\,dv\,du_0>0.
\end{split}
\end{equation}
The physical factor is $\varepsilon^2$, so the two witnesses have the same sign.

For the Gaussian interaction,
\[
\begin{gathered}
 W_t(x,y)=(ab)^{-1/2}e^{-x^2/a-y^2/b},\\
 a=1+4s\le3,\qquad b=1+4u\le5/3.
\end{gathered}
\]
Exact rectangle integration yields
\begin{equation}\label{q5:eq:mu1d}
 \mu=K e^{-7/8}\int_0^\infty
 \frac{4e^{2t}s^2}{a^{3/2}b^{1/2}}
 \left(1-e^{-q^2d^2/b}\right)dt,\qquad d=1/2.
\end{equation}
A compact-interval form is convenient for exact verification. Put $z=e^{-2t}$, $A(z)=3-2z$ and $B(z)=(5-2z^3)/3$. The Jacobian is $dt=-dz/(2z)$, so
\begin{equation}\label{q5:eq:compactintegral}
\begin{gathered}
 \mu=K e^{-7/8}\int_0^1 F(z)\,dz,\qquad F(0)=0,\\
 F(z)=\frac{(1-z)^2\bigl(1-e^{-z^3/[4B(z)]}\bigr)}
 {2z^2 A(z)^{3/2}B(z)^{1/2}}\quad (z>0).
\end{gathered}
\end{equation}
On $[0,1]$, $1\le A\le3$, $1\le B\le5/3$ and $1\le(AB)^{3/2}<15$. Apply $v/2\le1-e^{-v}\le v$ to $v=z^3/(4B)\in[0,1/4]$. Cancellation of $z^2$ gives
\begin{equation}\label{q5:eq:compactbounds}
 \frac{z(1-z)^2}{240}\le F(z)\le\frac{z(1-z)^2}{8},\qquad
 \int_0^1F(z)\,dz\ge\frac1{2880}.
\end{equation}
The upper bound proves continuity at the removable endpoint; elsewhere the integrand is continuous. The integral lower bound follows by integrating the lower polynomial. Using \eqref{q5:eq:Kbounds} and $e^{-7/8}>1/3$ yields
\begin{equation}\label{q5:eq:mu0}
                    \mu>\frac1{86400}>\mu_0:=\frac1{100000}.
\end{equation}
Reversing the first population's two transverse endpoints is its label transposition at the seam and changes $\Psi_1$ there from $-\mu$ to $+\mu$. It is not asserted to negate the entire off-seam path.

\subsection{Full openings and connectors}
For $\eta\in\{1,-1\}$ and $|s_0|\le r_0:=1/100000$, define
\begin{align*}
 X_1(s_0)&=(-s_0/2,s_0/2,-s_0/2,s_0/2,1),\\
 Y_1^\eta&=(-\eta d/2,\eta d/2,-d/2,d/2,0),\\
 X_2(s_0)&=(-s_0/2,s_0/2,-1,-s_0/2,s_0/2),\\
 Y_2^\eta&=(-\eta d/2,\eta d/2,0,-d/2,d/2).
\end{align*}
Write $R_j^\eta(s_0)=(X_j(s_0),Y_j^\eta)$. Both exact Vandermondes give
\begin{equation}\label{q5:eq:openingvalue}
 \Psi_0(R_j^\eta(s_0))
 =K s_0^2(1-s_0^2/4)e^{-(1+s_0^2)/2-3d^2/2}\ge0.
\end{equation}
Put $\tau_1=(12)(34)$, $\tau_2=(12)(45)$, and let $J$ reflect all transverse coordinates. Directly, for both values of $j$ and $\eta$,
\begin{equation}\label{q5:eq:evenness}
              \tau_jJ R_j^\eta(s_0)=R_j^\eta(-s_0).
\end{equation}
The Gaussian Hamiltonian commutes with $J$ and its continued ground branch is $J$-even. Each $\tau_j$ has total sign $+1$. Thus the restrictions of $\Psi_1$ to all four diagonals are even, with zero first derivative at zero. This coordinate map, not an assumption about x-reflection with a fixed spectator, supplies the needed symmetry.

\begin{lemma}[Curvature and diagonal margin]\label{q5:lem:curvature}
For either unit longitudinal direction $D_j=X_j'(s_0)\cdot\nabla_X$,
\[
                  \norm{D_j^2\Psi_1}_\infty<34000.
\]
Use $\eta=1$ when $g<0$ and $\eta=-1$ when $g>0$. Then throughout either chosen diagonal,
\[
           \sgn(g)\Psi_1(R_j^\eta(s_0))\ge b_0:=1/200000.
\]
\end{lemma}
\begin{proof}
For any unit longitudinal $D$, each of the four factors in $P$ has coefficient norm $\sqrt2$. With $R=|X|$,
\[
 |P|\le4R^4,\quad |DP|\le16R^3,\quad |D^2P|\le48R^2.
\]
The radial Gaussian maxima $m_k=\sup_{R\ge0}R^ke^{-R^2/2}=(k/e)^{k/2}$ satisfy $m_2<1$, $m_3<2$, $m_4<3$, $m_5<5$, $m_6<12$. Differentiation of \eqref{q5:eq:psi0five} gives
\[
 \norm{\Psi_0}_\infty<3,\quad
 \norm{D\Psi_0}_\infty<13,\quad
 \norm{D^2\Psi_0}_\infty<51.
\]
For $D_j$, the ten pair slopes have four magnitudes $1$, four magnitudes $1/2$, and two zero. Thus $\norm{D_jV}_\infty\le6$, $\norm{D_j^2V}_\infty\le10$. Set $f=QV\Psi_0=(V-c)\Psi_0$, $|c|\le10$. The product rule gives
\[
\begin{gathered}
 \norm f_\infty\le60,\qquad \norm{D_jf}_\infty\le278,\\
 \norm{D_j^2f}_\infty\le1206,\qquad \norm f_2\le10.
\end{gathered}
\]
The integrated Mehler representation, differentiated twice, yields for $S_t=e^{-tH_0}$
\[
 \norm{D_j^2S_tf}_\infty
 \le\norm{D_j^2f}_\infty+2\norm{D_jf}_\infty+2\norm f_\infty\le1882.
\]
Here the longitudinal mean contracts by $\operatorname{sech}t$ and its variance is $\tanh t$. The prefactor includes $e^{-\tanh(t)|X|^2/2}$, which bounds its first and second derivative product terms by the displayed constants.

For the differentiated kernel itself,
\[
 \norm{D_j^2S_\tau}_{\infty\to\infty}\le3+2/\tau.
\]
Indeed its conditional longitudinal score has mean $-\tanh(\tau)(D_jX)$, variance $1/[\sinh\tau\cosh\tau]$, and second log derivative $-\coth\tau$. Bounding the absolute second kernel derivative by the score second moment plus $\coth\tau$, and using the Gaussian maximum, proves the inequality.

Split $\Psi_1=-\int_0^\infty e^{-t(H_0-E_0)}f\,dt$ at $t_0=1/4$. Since $e^{E_0t_0}<60$, the short part is bounded by $1882\cdot60/4=28230$. At $t_0/2=1/8$, $h_{1/8}\le(2/\pi)^{5/2}<4/9$. Splitting the smoothing interval in half and then using the sector gap bounds the integrated long part by $60\cdot19\cdot(4/9)\cdot10=15200/3$. Thus
\[
 \norm{D_j^2\Psi_1}_\infty<99890/3<34000.
\]
The smooth bounded source derivatives and these integrable estimates justify differentiation of the reduced inverse.

By \eqref{q5:eq:evenness}, each restriction has derivative zero at the seam. Applying the mean value estimate first to its derivative and then to the restriction bounds the change by $34000r_0^2=17/5000000$ throughout $[-r_0,r_0]$. The signed seam value exceeds $\mu_0$, leaving a margin greater than $33/5000000>1/200000$. This proves the assertion for each coupling-appropriate orientation without needing the sharper Taylor factor $1/2$.
\end{proof}

Take the common reference $X_*=(-1/2,1/2,-1,0,1)$, $Y_*=0$. Connect each $R_j^\eta(r_0)$ to $R_*$ by straight interpolation in all ten coordinates. Along such a connector the A gap is at least $r_0$. Of the two adjacent B gaps, one is at least $r_0$ and the other at least $1-r_0/2>1/2$; their sum is at least $1$. Therefore $P(X)\ge r_0^2/2$. Convexity of squared norm gives $|X|^2\le5/2$ and $|Y|^2\le1/4$. Consequently
\begin{equation}\label{q5:eq:connectormargin}
 \Psi_0>\frac{r_0^2}{180}>a_0:=\frac{r_0^2}{200}
                         =\frac1{2000000000000}.
\end{equation}
Apply $\tau_jJ$ to obtain the other connector, from $R_j^\eta(-r_0)$ to $\tau_jR_*$, with exactly the same values and margin. This specifies every required connector. The spectator spacing is fixed at one throughout the construction of the witness, and the selected same-species pairs are transversely separated at the seam.

\subsection{Coupling budget and topology}
For $g_0=10^{-16}$, exact rational arithmetic verifies
\[
 g_0<1/80,\qquad 25600g_0<b_0/2,\qquad640g_0<a_0/2.
\]
Equations \eqref{q5:eq:fiveconstants}, \eqref{q5:eq:openingvalue} and Lemma~\ref{q5:lem:curvature} make the exact state positive throughout both openings. Equations \eqref{q5:eq:fiveconstants} and \eqref{q5:eq:connectormargin} make it positive on all connectors. Thus $R_*$ is joined to both $\tau_1R_*$ and $\tau_2R_*$ inside its positive nodal domain.

The permutations $\tau_1,\tau_2$ generate the total-sign-even subgroup of $S_2\times S_3$. Their product supplies a 3-cycle in $S_3$; either generator supplies the odd--odd coset. The subgroup has six elements and index two, and stabilizes the reference domain.

Finally Lemma~\ref{lem:tiling} excludes remote components. The permutation orbit exhausts all domains, and the stabilizer has index two. A single transposition reverses the sign, so there are exactly two domains. This proves Theorem~\ref{q5:thm:five}, including its closed nonzero interval endpoints.

The finite lower-degree term is essential: centered $\cR_3$ vanishes, but the exact physical response retains $\varepsilon^2\cR_2$, with a different time weight. Both adjacent witnesses, their full neighborhoods and all connectors have been certified. This does not establish a finite-cofactor sign theorem for arbitrary populations or spectator geometries.

\section{Examples and boundaries}\label{sec:examples}
\subsection{Bounded and singular interactions}
A constant, $\cos x$ or $\cos x+\cos y$ is additive and remains in the factorial branch. A nonzero bounded square well of compact support is nonadditive and yields two domains at sufficiently weak nonzero coupling, despite its discontinuity. A signed combination of radial Gaussians can be tuned to have a zero centered response without being additive, as Fig.~\ref{fig:response} illustrates. Parity can also make centered witnesses fail when the population parities differ. For the bounded nonnegative interaction $1+\sin(0.7x)\sin(1.2y)$ with the parameters of Fig.~\ref{fig:response}, the OU contraction of $D_2w$ is proportional to
\[
e^{-0.7^2s_x-1.2^2s_y}\sin(0.7r_xh)\sin(1.2r_yz).
\]
Thus the entire $z=0$ response slice vanishes although off-axis values need not. Neither one value nor one displacement slice is an adequate nullspace test.

The planar inverse-distance interaction and, more generally, $|r|^{-s}$ for $0<s<2$ satisfy \eqref{eq:kato}: scaling gives a small-time modulus of order $T^{1-s/2}$, and the potential is bounded away from its origin. They are nonadditive, as is seen from their mixed derivative away from zero. Thus both signs fall under Theorem~\ref{thm:main}. Here inverse distance means particles confined to a plane interacting through $1/|r|$, not the logarithmic two-dimensional electrostatic Green function.

\subsection{A critical Kato family}
For $r>0$, define
\begin{equation}\label{eq:J}
J_\beta(r)=\int_1^\infty\frac{e^{-\alpha r^2}}{(1+\log\alpha)^\beta}\,d\alpha.
\end{equation}
Its value at $r=0$ is immaterial. For $\beta>1$, direct Gaussian integration gives $\int_{\R^2}J_\beta=\pi/(\beta-1)$, while
\[
J_\beta(r)\sim\frac1{r^2[\log(1/r^2)]^\beta}
\]
as $r\downarrow0$. Thus it is outside every local $L^p$, $p>1$. Radial monotonicity places the maximum heat occupation at zero, giving
\begin{equation}\label{eq:Jmodulus}
\kappa_{J_\beta}(T)=\frac14\int_0^\infty
\frac{\log(1+4Te^u)}{(1+u)^\beta}\,du.
\end{equation}
It is Kato precisely when $\beta>2$. For $a=\log(1/(4T))\to\infty$, subtracting $(u-a)_+$ gives
\begin{equation}\label{eq:Jasym}
\kappa_{J_\beta}(T)\sim
\frac{(1+a)^{2-\beta}}{4(\beta-1)(\beta-2)}.
\end{equation}
The softplus correction is $O(a^{-\beta})$. The theorem therefore applies beyond the usual $L^p$, $p>1$, sufficient conditions, with potentially very slow Kato decay (Fig.~\ref{fig:kato}).

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{kato.pdf}
\caption{Critical Kato moduli from \eqref{eq:Jmodulus}. Solid curves use one-dimensional quadrature with the leading tail integrated analytically; dashed curves show \eqref{eq:Jasym}. The horizontal coordinate is $\log(1/(4T))$, so large values mean very small times. The admissible range is $\beta>2$; decay near $\beta=2$ is slow. These are potential-class diagnostics, not estimates of the nodal coupling threshold.}\label{fig:kato}
\end{figure}
For $k=2$, put $R_\alpha=\cR_2[e^{-\alpha|r|^2}](0,0)$. Gaussian integration gives
\begin{equation}\label{eq:Ralpha}
\alpha R_\alpha=\frac1{16}\int_0^\infty
\frac{e^{-\delta t}s_x^2\,dt}
{[s_x+(4\alpha)^{-1}]^{3/2}[s_y+(4\alpha)^{-1}]^{3/2}}.
\end{equation}
The integrand is nonnegative. Splitting at small fixed time and using $s_x,s_y\sim t$ shows $e^uR_{e^u}=u/16+O(1)$. Consequently $\cR_2J_\beta(0,0)$ diverges for $1<\beta\le2$. This diagnoses a real failure of the response argument outside Kato; it does not classify exact nodes there.

\subsection{Why unrestricted nonadditivity is false}
The inversion-even function $w(x,y)=xy$ is nonadditive but fails global uniform local mass and is not in $\K_2$. Its pair sum satisfies
\begin{equation}\label{eq:xy}
\sum_{a<b}(x_a-x_b)(y_a-y_b)
=L\sum_a x_ay_a-\left(\sum_a x_a\right)\left(\sum_a y_a\right).
\end{equation}
The center of mass is unperturbed. In each relative coordinate the quadratic potential matrix has diagonal entries $\omega_x^2,\omega_y^2$ and off-diagonal entry $gL$. A common rotation diagonalizes it, with positive distinct eigenvalues for sufficiently small $|g|$. In the rotated weak axis $u$, the polynomial $\Delta_N(u)\Delta_M(u)$ is translation invariant and harmonic: each Vandermonde is harmonic because its Laplacian is an alternating polynomial of degree below the minimum alternating degree. Multiplying by the positive rotated relative Gaussian and the center-of-mass Gaussian gives an exact sector eigenfunction. If $\Omega_-,\Omega_+$ are the relative frequencies and $d=N(N-1)/2+M(M-1)/2$, its energy is
\begin{equation}\label{eq:xyenergy}
E(g)=\frac{\omega_x+\omega_y}{2}
+\frac{L-1}{2}(\Omega_-+\Omega_+)+d\Omega_-.
\end{equation}
Indeed harmonicity eliminates the polynomial Laplacian, and homogeneity supplies $d\Omega_-$. The state agrees with \eqref{eq:psi0} at zero and is the weak-coupling sector ground by spectral isolation. Its rotated ordering walls retain $N!M!$ domains. Thus Gaussian square integrability or nonadditivity alone cannot replace the stated global Kato hypothesis.

\section{Verification and open questions}\label{sec:verification}
The continuum proof is analytic. The private source and evidence package retains the original through third-development lineage, the complete diagnostic record, reproducible figures, the finite-certificate derivations, an independent scientific stress test and a current verification guide. Sixteen inherited numerical programs were freshly replayed. The finite five-particle formula was independently checked against a full ten-pair Gaussian heat contraction at centered and displaced seams, with both adjacent choices and transverse orientations. Floating-point agreements diagnose implementation errors; none supplies a lower bound used in the theorems. No public release identifier is yet available.

The controls retain failures as well as agreement. A naive Gaussian-scale cutoff at $e^{20}$ missed about $71.68\%$ of the centered $J_{2.25}$ response; an analytically controlled tail restores agreement. Moderate spectator spacing can give a large error or a different response sign. A tuned centered zero or a small quadrature residual is not a continuum or interval certificate. The finite-spectator example in Section~\ref{sec:five} is certified by its exact cofactor identity and analytic inequalities, not by extrapolating a confluent limit.

The expanded Lean supplement contains 18 accepted modules, including one dependency-audit module, with 162 public theorem or lemma declarations. It also audits 55 definitions or abbreviations and 4 type declarations, giving 221 named dependency checks. The 9 deliberately false control modules are rejected, not accepted results; there are 27 source modules in total. Accepted dependencies are limited to the usual foundational axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Inherited checks cover finite cofactor and seam-slot algebra, scalar resolvent identities, exchange reachability, the generic three-factor star identity, the exact $S_2\times S_3$ kernel and conditional rational coupling budgets.

The five-particle extension uses the actual configuration space $(\R^5)^2$. It proves the amplitude identity and lower bound, the Gaussian opening and connector formulas and their margins, continuity and the integral bounds in \eqref{q5:eq:compactbounds}, and the two-mean-value curvature consequence. Actual population permutations and transverse reflection supply both seam orientations and diagonal evenness. The resulting continuous positive paths join the reference to both physical exchange images. The population action is then constructed on the actual nonzero configuration space and its connected components; continuity separates odd images by the intermediate value theorem. The final conditional theorem concludes that this actual connected-component type has cardinality two. It neither substitutes arbitrary domain labels nor assumes positivity of the completed paths.

The formal theorem retains precise analytic hypotheses: the original-orientation physical seam identity in \eqref{q5:eq:compactintegral}, twice differentiable restrictions with the displayed curvature bound, the first-order branch symmetries, the exact-state remainder and global error bounds, continuity and antisymmetry, and ground-state orbit exhaustion. The last condition is essential to exclude remote components. The Schr\"odinger identification of the supplied functions, $L^2$ normalization, the many-body heat/cofactor identity and its change of variables, spectral-projector and harmonic-semigroup estimates, the general Kato bounds and tiling remain analytic. The general arbitrary-population classification is not formalized. Exact declarations, source hashes, intended control failures and reproduction commands are provided in the supplement. Neither numerical replay nor this conditional formal coverage replaces the analytic proof.

The explicit examples close the three ingredients that a spectral isolation radius alone lacks: finite seam margins, complete connector minima and a continuous eigenvector remainder. Their intervals are very small. Improving numerical constants in nearby examples is not evidence of a new physical regime. Material next questions are useful a posteriori continuous eigenfunction error bounds, a scalable multi-spectator positivity result, and effective estimates for singular global-Kato interactions. General nonharmonic classification, population-one cases, strong coupling and uniform particle-number or confinement limits also remain open here. Connectivity implies no transport, superconductivity, mixing-rate, sign-problem or finite-temperature conclusion. The response inverse gives no noisy-data stability guarantee.

\section{Conclusion}
In the harmonic single-band family, additive pair interactions are exactly the weak-coupling obstruction to two labeled nodal domains. The full translated seam response detects every other interaction in the global absolute Kato class. A continuous dual-form heat representation, finite physical cofactors, a star exchange network and ground-state tiling connect the perturbative response to exact topology. For bounded interactions the same structure admits explicit global remainder bounds. Complete four- and five-particle geometries then give nonzero intervals without a spectator limit or numerical positivity assumption. The general classification remains qualitative, and the constructive intervals are sufficient examples rather than optimal thresholds.

\section*{Research contributions}
Mark Gladden directed this work through EQP AI and supervised its iterative development, criticism, formalization and manuscript preparation. OpenAI models contributed substantively to derivations, code, literature comparison, criticism, formalization and writing. The retained evidence distinguishes analytic arguments, numerical diagnostics and kernel-checked conditional statements. Internal AI criticism and verification are not external human peer review.

\balance
\setlength{\bibsep}{3pt plus 1pt minus 1pt}

\end{document}